\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ein}{\operatorname{Ein}}
\title{Algebraic independence of $e$, Euler's constant\\and the Euler--Gompertz constant}
\author{Christopher D. Long}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
We extend Gu's arithmetic interpolation argument to prove algebraic
independence of $e$, Euler's constant $\gamma$ and the Euler--Gompertz
constant $\delta$ over the rationals. The proof relies on the comparison
arguments of Gu and OpenAI. In the three-variable problem the leading
coefficient in the winding number can depend on a monodromy invariant.
We apply a B\'ezout identity to all coefficients of a Lagrange
interpolant. The resulting polynomial in the translation operator
has the form needed for Gu's real cuts, with a bounded number of
exceptional turns.
\end{abstract}

\section{Introduction}
Put $z=e^{-1}$ and
\[
 \delta=\int_0^\infty\frac{e^{-t}}{1+t}\,dt,\qquad
 a=\Ein(1)=\int_0^1\frac{1-e^{-t}}t\,dt=\gamma+z\delta .
\]
Here $\gamma$ denotes Euler's constant. The identity is \cite[(1.1)]{Gu}.
Rivoal's proof of \cite[Theorem 2(ii), \S5]{Riv} gives algebraic
independence of $z$ and $a$ by specialization at one, with
$a=-\mathcal E(-1)$ in his notation. See also Hessami Pilehrood and
Hessami Pilehrood \cite[(30) and the paragraph before Corollary 3]{HP}.
This gives a lower bound of two for the transcendence degree of the
triple. Krisman \cite[Theorem 1.7]{K} studies the number of algebraic
values among $\gamma$ and several scaled Gompertz integrals.

OpenAI \cite{II} proves transcendence of $\gamma$ by arithmetic
interpolation using \cite{I}. Gu \cite[Theorem 1.1]{Gu} extends this
method to algebraic independence of $\gamma,\delta$. We show how to
adjoin the exponential value as well.
\begin{theorem}
With the comparison results used in \cite[\S\S2--7]{Gu},
$e,\gamma,\delta$ are algebraically independent over $\Q$.
\end{theorem}
The two known pairs leave a logical gap. For instance, with independent
indeterminates $s,t$, set $(z',\gamma',\delta')=(s,t,s+t)$.
Then both $(\gamma',\delta')$ and $(z',\gamma'+z'\delta')$ are
algebraically independent, yet $\delta'=\gamma'+z'$.
We use the proof of \cite{Gu}, specifically its comparison of
horizontal solutions on successive circles. Section~2 replaces
\cite[\S5.1]{Gu}. Section~3 verifies the hypotheses needed for the
rest of that comparison, including the changes of weight.

\section{Interpolation with polynomial multipliers}
\subsection{The invariant coordinate}

Since $\Q(e,\gamma,\delta)=\Q(z,a,\gamma)$, a dependence would give
\[
 P(\gamma,a,z)=0,\qquad P(X,A,Z)=\sum_{j=0}^r p_j(A,Z)X^j
 \in\Q[A,Z][X],\qquad r\ge1 .
\]
Take the minimal polynomial over $\Q(z,a)$, clear denominators and
divide out the content in $\Q[A,Z]$. All nonzero denominators and the
content evaluate nontrivially by independence. The coefficients then
generate the unit ideal in $\Q(Z)[A]$, a univariate polynomial ring
over a field, by Gauss's lemma. Clearing denominators in a B\'ezout
identity gives
\begin{equation}\label{bez}
 \sum_{j=0}^r q_j(A,Z)p_j(A,Z)=h(Z)=Z^\nu h_0(Z),
 \quad q_j\in\Q[A,Z],\quad h_0(0)\ne0 .
\end{equation}
We only require a nonzero polynomial $h$. For example, the coefficients
of $AX+Z$ generate a proper ideal in $\Q[A,Z]$.

Use Gu's labels $U,V,Z,B$ and write $D=V-U$ in this note only
(Gu uses $D$ for a differential operator). For $\beta=2\pi i$ set
\[
 a_k(F)=F(-\gamma+k\beta,z\delta+k\beta,z,\beta),\qquad
 R_k=P(-U+kB,D,Z).
\]
Thus $a_k(D)=a$ and $a_k(R_k)=0$. The coefficient of $k^r$ is
$B^rp_r(D,Z)$, which need not depend only on $B,Z$.

\subsection{Recovering a translation polynomial}
On a full turn the two labels $U,V$ both increase by $B$
\cite[Proposition 2.3]{Gu}. The factor $p_r(D,Z)$ left by leading
coefficient extraction therefore persists on every turn. The point of
\eqref{bez} is that we can eliminate $D$ without dividing by a label.
\begin{lemma}\label{key}
For an interval $I$ of $n>r$ consecutive integers with $|k|=O(n)$,
write $m=n-r$. There are $C_S\in\Q[U,V,B,Z]$ such that
\begin{equation}\label{main}
 B^{rm}h(Z)^m=\sum_{\substack{S\subset I\\|S|=r}}
 C_S\prod_{k\in I\setminus S}R_k .
\end{equation}
Each multiplier has total degree $O_P(m)$ and polynomial coefficient
bit size in $n$. Each summand vanishes under $a_k$ for all $k\in I\setminus S$.
\end{lemma}
\begin{proof}
For $J\subset I$ of size $r+1$ interpolate in $X$ at $x_k=-U+kB$.
Multiplying the Lagrange formula by $B^r$ gives
\[
 B^rP(X,D,Z)=\sum_{k\in J}R_k
 \frac{\prod_{l\in J\setminus\{k\}}(X+U-lB)}
 {\prod_{l\in J\setminus\{k\}}(k-l)} .
\]
This is a polynomial identity, even at $B=0$. Apply the linear functional
$F\mapsto\sum_j q_j(D,Z)[X^j]F$ to obtain
$B^rh(Z)=\sum_{k\in J} b_{J,k}R_k$, where $b_{J,k}$ is that functional
on the displayed fraction. Each $b_{J,k}$ has bounded degree and
coefficient sum in absolute value at most $O_P(n^r)$.
For example, when $P=AX+Z$, two turns $i,j$ give
$(x_j R_i-x_i R_j)/(j-i)=BZ$.

Expand $m$ copies in succession, taking $J$ to be the first $r+1$
unused indices on each branch and marking only the chosen $k$ as used.
Before the last choice at least $r+1$ remain. Group by the final unused
set $S$. This gives \eqref{main}, with each $C_S$ a sum of products of
$m$ multipliers. There are at most $(r+1)^m$ branches. A common
denominator divides $(c(n!)^r)^m$ for a fixed integer $c$ clearing
the $q_j$. Submultiplicativity of the absolute coefficient sum gives
polynomial bit size after grouping. The factor $R_k$ survives grouping
for every $k\notin S$, proving the vanishing.
\end{proof}

\section{Proof of Theorem 1}
\subsection{The lists and their expansion}
A label $Z^l U^iV^jB^{N-i-j}$ in \cite[\S2]{Gu} specifies a horizontal
column of a rational connection. The power of $Z$ records integer
translation in the inverse Laplace transform. For a polynomial label
$F$ the compact lift $Y_F$ and the sectorial lift on turn $k$ differ by
$a_k(F)E(x)$, where $E$ has only a last coordinate, $e^x$.
Hence a zero of $a_k$ permits switching between lifts on that turn.
A request in \cite[(3.3)]{Gu} is the sum of the images of shifted
copies of the generating object $Q_h$ along a list of columns at
width $h$. At equal shifts the list can be changed by rational
spanning identities of polynomial bit size, by the inclusion rule
following \cite[Proposition 6.9]{II}.

To avoid confusion, $r$ here denotes the fixed polynomial degree,
which is distinct from the mesh depth of \cite{Gu}. We write $m$
for the number of factors in Lemma~\ref{key}, never for the moment
multiplicity. The width $h$ is unrelated to the polynomial $h(Z)$. A range $\theta$ specifies the
translation and weight intervals $[a_-,a_+]$ and $[N_-,N_+]$
and a degree bound $d$ as in \cite[(5.4)]{Gu}. For a polynomial $g$
the list $\mathcal L_\eta(\theta)$ consists of
\[
 Z^l g^\eta U^i V^j B^{N-i-j},\quad
 a_-\le l\le a_+-\eta\deg g,\quad i+j\le d,\quad N_-\le N\le N_+ .
\]
Here $i,j$ are nonnegative. We will spend $m$ powers of $g$ in
a comparison between circles and recover them upon an interior return.

Use exactly the parameters of \cite[(5.2)--(5.4)]{Gu}, with $d_0=r$,
$m=M_0$, $g=(1-Z)h_0$ and $\nu_0=\nu$. Thus $g(0)\ne0$ and
$g$ is nonconstant. In a label let weight mean total degree in $U,V,B$,
with $Z$ of weight zero. At $\eta\ge m$ replace Gu's (5.5) for
$Z^l g^\eta U^iV^jB^{N-i-j}$ by the sum over $S$ of the labels
\begin{equation}\label{labels}
 Z^{l-\nu m}g^{\eta-m}U^iV^jB^{N-i-j-rm}
 (1-Z)^m C_S\prod_{k\in I\setminus S}R_k .
\end{equation}
Equality follows from \eqref{main}. We verify the points at which the
shape of these labels matters.

\paragraph{Ranges.}
In Gu's notation $m=O(W^2(\log W)^{3/5})$, $D_c=\lceil W^4\rceil$,
$R=\lceil W^{100}\rceil$, $N_c=\lceil W^{20}\rceil$ and $d=O(W^7)$.
Hence $l\ge R/2$ and $N\ge N_c/2$ for large $W$, so neither displayed
power becomes negative. After removing $g^{\eta-m}$ the $Z$ exponents
lie between $l-\nu m$ and $l+O_P(m)$, the $U,V$ degree is at most
$d+O_P(m)$, and weights lie in
$[N-rm,N+O_P(m)]$. In particular the upper weight can increase.
All changes fit one enlargement by $D_c$ on both sides in (5.4).
Indeed $l\le a_+-\eta\deg g$, leaving room for the retained power.
Grouping by weight and monomial after removing this power proves
membership in the span of $\mathcal L_{\eta-m}(\theta+1)$.
There are polynomially many labels since $r$ is fixed. The four
variables, polynomial degrees and the lemma give polynomial support
and bit bounds, also after multiplication by the remaining factors.

\subsection{Comparison on a path}
\paragraph{Exterior steps.}
Keep each entire expression \eqref{labels} as one column during an
exterior part. Its individual monomials need not vanish.
Gu's compact and sectorial lifts are linear on the full direct sum,
including across weights (\cite[\S2]{Gu}). Only $a_k$ needs to be
multiplicative. Thus Lemma 6.3 there applies with the same exceptional
set $S$ and the same bounds on the logarithms of column sizes.
Indeed, on each step where the column is active near the switching
circle, a turn in $S$ would give a bump greater than one in
\cite[(6.6)]{Gu}. Away from that circle the two possible sectorial
determinations differ across the negative ray by a multiple of $E$.
The positive part of the logarithm of the coefficient size is bounded
above by a polynomial in Gu's parameter $L$, using
$\log^+|a_k(F)|\le\operatorname{poly}(L)$. The depth estimate in
\cite[Lemma 6.3]{Gu} therefore still exceeds $500T$ on the far side,
so the difference acts as zero by \cite[Theorem 5.5]{II}.
The charge in \cite[\S6.4]{Gu} is still $jr\epsilon_0$ for $j$ remaining steps,
with $J_0r\epsilon_0=o(\rho)$. On changing the logarithm at merger,
$(U,V)\mapsto(U+tB,V+tB)$ for an integer $t$ preserves the weight,
degree bound, translation support and factor $g^{\eta-m}$. No further
vanishing is needed there.

\paragraph{Interior steps.}
The next enlargement puts every expanded label in the ordinary span
of degree at most the new $d-1$. Gu's Lemmas 5.2 and 5.3 apply to the
unchanged local lists because $g$ is univariate with nonzero constant
term. In particular $\eta\deg g+d=O(W^7)$ still gives the short intervals
used for the normal derivative estimate.

Here is why the univariate conclusion in Lemma~\ref{key} is essential.
Fix a weight and put $\mu=\eta\deg g$ for $\eta>0$. Let $\mathcal L$
be the local span and $\mathcal V$ its sum with all ordinary columns
of degree at most $d-1$. For the change $C$ of determination on a
gap as in \cite[Lemma 5.2]{Gu}, $C-1$ lowers degree and preserves
translation exponents. Thus $C\mathcal V=\mathcal V$. On an interior
gap at distance greater than $\mu+d+1$ from the ends of the long
interval, the first and last $\mu$ translation powers each represent
the residue ring modulo $g^\eta$ since $g(0)\ne0$. On these two
sets $C$ acts by the identity and a full turn $\mathcal T^{\pm1}$,
respectively, by \cite[(2.11)]{Gu}. In homogeneous coordinates
$U/B,(V-U)/B$, the full turn translates only the first coordinate
by one. Thus $1-\mathcal T^{\pm1}$ maps degree at most $d$ onto degree
at most $d-1$ by triangular antidifferencing. Homogenizing back is
valid since $N\ge d$. For $F\in\mathcal V$ antidifference the residue
of $CF$, then subtract the last representative of the result from
the first. The difference $F_0$ belongs to $\mathcal L$ and
$C(F-F_0)$ belongs to $\mathcal L$. This proves
$\mathcal V=\mathcal L+C^{-1}\mathcal L$ even for multiple roots.
The systems have polynomial dimensions and bit bounds, so rational
solutions of polynomial bit size suffice by minors.

On a gap in a local interval $I_l$ inside the long interval
$\mathcal I$, the ratio of the inward Green derivatives for
$\mathcal I$ and $I_l$ is at most
$\sqrt{|I_l|/|\mathcal I|}=O(W^{-93/2})$. This is smaller than
$(\log W)^{-3}/4$. Thus the two shifts in \cite[(5.8)]{Gu} glue
superharmonically as in Lemma 5.3 there. On gaps outside $I_l$ the
local span based at $l$ is preserved. Near the two ends the common
shift uses only invariance of $\mathcal V$. On exit the local list expands
by \eqref{labels} at a common determination. These are precisely the
entry and exit inclusions in the proof of Proposition 6.1. The path,
stopping law and number of enlargements in Lemma 6.2 and \S6.4 are
unchanged. The local heat inequality \cite[Proposition 7.13]{II}
compares the sum using separate shifts for the columns in one matrix.
Its polynomial column bound holds after grouping. In particular the
failure probability and expected future charges in \cite[(6.7)]{Gu}
are paid once for the list.

\subsection{Closing the argument}
The arithmetic passage (Lemmas 4.2--4.3 and Proposition 4.4)
uses only the original lists with this fixed $g$, never the multipliers.

In more detail, multiplication by $g^\eta$ on the translation
indices commutes with the regular residue and the period scaling.
It is injective on the indicated shorter range and has a rational
left inverse of polynomial bit size. Thus the calibrated frame
comparison of \cite[Lemma 4.2]{Gu}, using
\cite[Lemma 8.7, Corollary 8.9 and Theorem 9.4]{II}, applies.
The sectorial comparison uses the block polynomial rule and twist
principle \cite[Propositions 6.16--6.17]{II} on the full connection.
Neither its rank estimates nor its jet estimates involve the
coefficients $C_S$.

Consequently the proof of \cite[Proposition 6.1]{Gu} gives the same
comparison at each round. For clarity, in the direction of prediction
one starts with exponent $(i+1)m$ and ends at the old sites with
exponent $im$. Each interior return restores the former exponent.
There are at most $J_0+1$ parts of each kind, so the enlargements fit
$\theta_i-\theta_{i+1}=2J_0+10$. Starting from $\mathcal L_0(\theta_0)$ and alternating
Propositions 4.4 and 6.1 as in \cite[\S7]{Gu} gives width
$T(1-\rho)^{2k_*}$, energy and worst mean length at most $L^2$,
and the compact column for $Z^{2R}B^{2N_c}$ with sampling.
Indeed the initial number of columns is polynomial in $W$, hence
$L^{o(1)}$, and $k_*=O(\log L)$, $\rho=o(1)$ give final width
$TL^{-o(1)}$. The last inner start uses the single compact column
in the ordinary span, as in \cite[(6.2)]{Gu}.
On the two-coordinate subconnection the selected solution is
$\beta^{2N_c}(1,e^{x-2R}-1)$. The map
$(y_0,v)\mapsto e^{2R}\beta^{-2N_c}(y_0+v)$ gives the forbidden
exponential data of \cite[Proposition 3.1]{Gu}. This proves Theorem~1.\nobreak\hfill$\square$

\paragraph{Dependencies and disclosure.}
The proof uses the comparison arguments in the cited preprint versions,
including the finite-place obstruction of \cite[\S11]{II}. OpenAI
Codex was used for the mathematical argument, drafting, literature
search, checking and symbolic computations. The text is primarily
AI-generated. No part has been checked and understood by a human.

\end{document}